\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.89]{helvet}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{101010}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={A diagonal Ramsey bound below 3.105 to the power k},
 pdfauthor={Mack Grenfell},pdfsubject={Combinatorics, Ramsey theory},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\repo}{https://github.com/macklpgr/ramsey-row-bounds}
\newcommand{\src}[1]{\href{\repo/blob/v1/lean/#1.lean}{\texttt{#1}}}
\begin{document}
\color{ink}\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries A diagonal Ramsey bound below 3.105\textsuperscript{\textit{k}}\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 17 December 2026}\par}
\endgroup\vspace{11pt}

\noindent\textbf{Abstract.}
We prove that $R(k,k)\le\lfloor 3.1049885226^k\rfloor$ for all sufficiently large $k$.
We extend Tanaka's simultaneous neighbourhood argument by retaining the
difference between the two row second moments at each pivot. A sharp
inequality for positive semidefinite kernels controls the cost of this
difference. Two choices of tilt, each used in both colour orders, realise
a piecewise linear upper bound on that cost. The resulting finite certificate
and its implication for every two-colouring are verified in Lean~4.

\section{The bound}

Write $R(k,m)$ for the least $n$ such that every red--blue colouring of
$K_n$ has a red $K_k$ or a blue $K_m$. All logarithms are natural.
Put
\[
 U=0.56650500947,\qquad \beta=\exp(2U)=\exp(1.13301001894).
\]
\begin{theorem}\label{main}
There is an absolute constant $C$ such that for all positive integers $k,m$,
\begin{equation}\label{unequal}
 R(k,m)\le 1+\floor{\exp\{U(k+m)+C\}}.
\end{equation}
For every $b>\beta$ and all sufficiently large $k$ we have
$R(k,k)\le\floor{b^k}$. In particular,
\[
 \limsup_{k\to\infty}R(k,k)^{1/k}\le\beta<3.1049885226.
\]
\end{theorem}

Campos, Griffiths, Morris and Sahasrabudhe \cite{cgms} first reduced
the exponential base below four. Recent estimates include the weighted
induction of Zhao, Booth-Clibborn and Schwahn \cite{zbs} and the bound
$3.4451^k$ of Chen, Fan and Wang \cite{cfw}. Our starting point is
Tanaka's bound $\floor{3.115^k}$ \cite{tanaka,lean}. We use his two
sets of common neighbours, his concentration estimates and his
simultaneous induction. The proof below explains the changes to this
argument. The accompanying Lean development includes the starting
estimates and checks the entire implication from the definition of a
two-colouring. We give no numerical threshold for $k$.

The main change concerns when to average. At one pivot either colour
can have the larger second moment. If one sums over the pivots first,
the two imbalances can cancel. We apply four inequalities to the same
pivot and keep the strongest one before summing. One pair of tests allows a positive
error. Its role is to control the rows on
which the imbalance is large.

\section{A sharp inequality for rows}\label{rows}

Let $X,Y$ be real symmetric positive semidefinite matrices on a finite
index set. Give the indices weights $\mu_i\ge0$ with
$\sum_i\mu_i\le1$. We use $\E$ for summation against these weights,
with product weights for a double sum. In particular, $\E 1$ can be less
than one. Write
\[
 h_i=\E_j X_{ij},\quad g_i=\E_jY_{ij},\quad H_x=\E h,\quad H_y=\E g,
 \quad S=H_x+H_y,\quad F=\E_{ij}X_{ij}Y_{ij}.
\]
Assume $h_i,g_i\ge0$ and put $d_i=|h_i-g_i|$. For $w>0$ define
\begin{equation}\label{penalty}
 V_w(d)=\frac{d^2-(d-2w)_+^2}{4w}
 =\begin{cases}d^2/(4w)&0\le d\le2w,\\ d-w&d\ge2w.\end{cases}
\end{equation}
\begin{theorem}\label{sharp}
With these hypotheses,
\begin{equation}\label{row}
 F+2w\E V_w(d)\ \ge\ wS-w^2.
\end{equation}
Among all functions $V$ of $d$ with $V(0)=0$ for which \eqref{row}
holds universally in place of $V_w$, this is the pointwise least.
Necessity already holds for nonnegative rank-one matrices on two points
of total mass one.
\end{theorem}
\begin{proof}
Realise $X,Y$ as Gram matrices of vectors $a_i,b_i$ respectively.
Expand the squared norm of
$\E_i(a_i\otimes b_i)-t(\E a)\otimes(\E b)$. This gives
\begin{equation}\label{centred}
 F\ge 2t\E(hg)-t^2 H_x H_y \qquad(t\in\R).
\end{equation}
Put $r=\max(S,2w)$. On any row write $u=h+g$. Since $u\ge d$ and
$V_w(d)$ is nonincreasing in $w$,
\[
 2r V_w(d)\ge 2r V_{r/2}(d)=d^2-(d-r)_+^2
 \ge d^2-(u-S)^2 .
\]
Subtract from $u^2$ and average. The inequality $\E1\le1$ gives
$4\E(hg)\ge S^2-2r\E V_w(d)$. Take $t=2w/r$ in \eqref{centred} and
use $4H_x H_y\le S^2$ to obtain
\[
 F+2w\E V_w(d)\ge\frac{w}{r}\left(1-\frac{w}{r}\right)S^2
 =wS-w^2+\tfrac14(2w-S)_+^2 .
\]

For the converse fix $x,y\ge0$ and prescribe the pairs $(h_i,g_i)$
to be $(w,w)$ and $(x,y)$ with masses $1-p,p$, where $0<p<1$.
The matrices $X_{ij}=h_i h_j/H_x$ and $Y_{ij}=g_i g_j/H_y$ have
exactly these row means. Here
\[
 F=\frac{((1-p)w^2+pxy)^2}{((1-p)w+px)((1-p)w+py)}.
\]
The slack $F+2wpV(|x-y|)-wS+w^2$ vanishes at $p=0$. Its right
derivative must be nonnegative, so
\[
 2\{xy-w(x+y)+w^2+wV(|x-y|)\}\ge0 .
\]
Choose $x-y=d$ and $x+y=\max(d,2w)$. Substituting gives exactly
$V(d)\ge V_w(d)$ in the two ranges of \eqref{penalty}. This differentiates
only in the mass $p$ and uses no regularity of $V$.
\end{proof}

The cost we can realise with two tests has a simpler form.
\begin{corollary}\label{chord}
For $0\le\alpha<1$ and $b\ge0$, the substitution
$W(d)=\max(\alpha d,d-b)$ in \eqref{row} is valid universally if and only if
\[
 b\le\begin{cases}4w\alpha(1-\alpha)&0\le\alpha\le 1/2,\\
 w&1/2\le\alpha<1.\end{cases}
\]
\end{corollary}
\begin{proof}
By Theorem~\ref{sharp} the question is when $W\ge V_w$.
For $\alpha<1/2$ the first line covers the quadratic piece up to
$d=4w\alpha$ and falls below it immediately afterwards. On the remaining
range $d-V_w(d)$ increases to $w$ and then stays constant. Its value at
the crossing gives the first formula. For $\alpha\ge1/2$ the first
line covers the whole quadratic piece and the tail forces $b\le w$.
\end{proof}

\section{The four tests}\label{four}

We first isolate the contradiction used at the end of the graph
argument. Let $x=(x_{ij})$ and $y=(y_{ij})$ be two real symmetric
positive semidefinite matrices on the same set of pivots, with
$1-10^{-10}\le \E1\le 1$. Apply Section~\ref{rows} to the entrywise
squares $X=x^{\circ 2}$ and $Y=y^{\circ 2}$, which are positive
semidefinite by the Schur product theorem. Use the constants
\[
 \begin{aligned}
 A&=0.50458472169,&B&=0.56395141601,\\
 v&=0.01106744678,&D&=0.003087155 .
 \end{aligned}
\]
For scalar entries let $s=x+y$ and define
\[
 Q(x,y)=As+xy\{B(1+vs)^{16}+D+0.0072\}.
\]
Its coefficients are nonnegative. The coefficient of $x^2y^2$ is
$240Bv^2\ge9/550$. Applying the Schur product theorem to every remaining
monomial gives $\E_{ij}Q(x_{ij},y_{ij})\ge(9/550)F$.

Take $w=0.22$ and $\alpha=1/4$ in Corollary~\ref{chord}, so the
largest admissible offset is $0.165$. Multiplying \eqref{row} by
$9/550$ gives, with $q_i=\E_j Q(x_{ij},y_{ij})-0.0036(h_i+g_i)$,
\begin{equation}\label{lower}
 \E_i\{q_i+0.0072\max(d_i/4,d_i-0.165)\}\ge-0.000792 .
\end{equation}
\begin{lemma}\label{fourtests}
The following inequalities cannot hold at every pivot for both signs.
\begin{align*}
 q_i\pm0.0018(h_i-g_i)&<-0.000793,\\
 q_i\pm0.0072(h_i-g_i)&<\phantom{-}0.000395.
\end{align*}
\end{lemma}
\begin{proof}
At a fixed $i$ take the larger left side in each pair. Subtract
$0.0072\cdot0.165=0.001188$ from the second inequality. Both right
sides are now $-0.000793$. Taking the maximum and summing gives an
upper bound of $-0.000793\,\E1<-0.000792$, contrary to \eqref{lower}.
\end{proof}

The second pair improves the first precisely when $d_i>0.22$.
This is why it is useful even though its own upper bound is positive.
The rest of the proof constructs these four tests from any putative
counterexample to one of the final degree estimates.

\section{From neighbourhoods to row tests}\label{graph}

Call a vertex set $(k,m)$-free if it contains neither a red $K_k$ nor a
blue $K_m$. A line $(a,c)$ at constant $C$ in a fixed host asserts that
every nonempty $(k,m)$-free set $T$ satisfies
$\log |T|\le ak+cm+C$ for all $k,m$. We always include the reverse
line. We say a pair is supported if it dominates a convex combination
of available lines coordinatewise. Such a pair is itself a line.

Fix $p,q\ge0.16$ with $p+q=0.9999999$, supported pairs $(a,c),(b,d)$
and positive numbers $\tau,\sigma$. Set
\[
 u=\tau a,\quad z=\sigma b,\quad \eta=10^{-6},\quad
 J=\tau+\eta,\quad K=\sigma+\eta,\qquad J,K\le5.63 .
\]
Here $(b,d)$ lists the blue coefficient first. For a partial tilt $\theta$
put
\[
 B_p(\theta)=1-\theta+\theta/p,\qquad
 D_p(\theta)=p B_p(\theta)\log B_p(\theta)
 +(1-p)(1-\theta)\log(1-\theta).
\]
For a choice $(\phi,\theta,\lambda)$ define the price
\begin{align}
 \Pi(p,q;J,K,u,z)
  &=\exp\{-u-J\log p+K D_q(\theta)+3\eta\}\notag\\
  &\quad+\lambda\exp\{-z-K\log q+J D_p(\phi)+3\eta\}.\label{price}
\end{align}
The reflected price is $\Pi(q,p;K,J,z,u)$, with the same choice of
$(\phi,\theta,\lambda)$. Table~\ref{plans} gives the two choices. The
signs of $T$ in the polynomial will come from reflection. All terminating
decimals specifying the certificate are exact.

\begin{table}[ht]
\centering
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$T$ & $\phi$ & $\theta$ & $\lambda$ & $C_0$ & $L$\\
\midrule
0.0018&0.31006791432&0.31551484145&1.00319012335&0.85213816817&0.85133016817\\
0.0072&0.30057867302&0.32144662753&1.01296869306&0.85393202921&0.85431202921\\
\bottomrule
\end{tabular}
\caption{The two choices of tilt. Each price, in either order, must be at most
$L$. The comparison polynomial has constant term $C_0$.}\label{plans}
\end{table}

\begin{proposition}\label{project}
Suppose all four prices meet their caps and
\begin{equation}\label{projection}
 u+\sigma d\le(1+\tau+\sigma)U,\qquad
 z+\tau c\le(1+\tau+\sigma)U .
\end{equation}
Fix $\eps>0$, $p'>p$, $q'>q$ and any saving $M$.
For all sufficiently large $C$, in any host satisfying the supporting
lines at $C$, the following holds. If a $(k,m)$-free set of size $N$
has at least $\eps N$ vertices each with red degree at least $p'N$ and
blue degree at least $q'N$ inside the set, then
\[
 N\le\exp\{U(k+m)+C-M\}.
\]
\end{proposition}

\begin{proof}
We give the reduction to Lemma~\ref{fourtests}, specifying the parts
of Tanaka's argument that are reused. Consider row set $I$ and
column sets $Y,Z$, possibly overlapping. Require $I\cup Y$ to avoid a
red $K_k$, $I\cup Z$ to avoid a blue $K_m$, $Y$ to avoid a blue
$K_\ell$ and $Z$ to avoid a red $K_n$. Let $A_{ij},B_{ij}$ denote
red and blue adjacency, with zero diagonals. These matrices are
unrelated to the scalar coefficients $A,B$ of $Q$.

Choose one sufficiently large integer $H$ and let $h=1-J/H$,
$h'=1-K/H$. For probability weights $\nu,\omega$ on $Y,Z$ and
increments $\delta,\gamma\in(0,1]$ write
\[
 a_i=\sum_{j\in Y}\nu_j^h(A_{ij}-p-\delta),\qquad
 b_i=\sum_{j\in Z}\omega_j^{h'}(B_{ij}-q-\gamma).
\]
The joint estimate needed here is
\begin{align}
 (\delta\gamma)^H\sum_{i\in I}(a_i)_+^H(b_i)_+^H
 &\le |Y|^\eta |Z|^\eta\exp\{uk+zm+\Lambda\},\label{joint}\\
 \Lambda&=\tau(c\ell+C)+\sigma(dn+C)+\max(u,z)-\log 10^{-5}.\notag
\end{align}
The maximum pays for a singleton in either colour order. Indeed
$|Y|^\tau|Z|^\sigma\le\exp\{uk+zm+\tau(c\ell+C)+\sigma(dn+C)\}$.
The extra factor in \eqref{joint} leaves a fraction at most
$10^{-5}e^{-\max(u,z)}$ for the product $|Y|^J|Z|^K$.

\paragraph{One maximiser.}
If \eqref{joint} fails, minimise $k+m+|Y|+|Z|$ at fixed $\ell,n$,
then maximise its left side over both probability simplices and the
closed square of increments. Positivity discards the zero boundaries.
Normalise $(a_i)_+^H(b_i)_+^H$ to a probability $\mu_i$.
On the red side let $\xi_j=\nu_j^h/\sum_t\nu_t^h$,
$m_i=\E_\xi A_{i\cdot}$ and $r_i=m_i/(m_i-p-\delta)$ on the support.
Define
\[
 R_{ij}=H\,\E_\xi\left[
 (A_{i\cdot}/m_i-1)(A_{j\cdot}/m_j-1)\right].
\]
Use the analogous blue quantities $s_i,P_{ij}$ with
$\omega,h',q,\gamma$. Both $R$ and $P$ are Gram matrices.

We use the column and threshold estimates of
\cite[Lemmas 4.2--4.4]{tanaka}. Their inputs are minimality under
column deletion and the two clique moves, and maximality over weights
and thresholds. These inputs hold unchanged. The replacement of $z$
by $\max(u,z)$ in the additive allowance is constant throughout the
descent. There is a set $F$ of rows of mass at least $1-10^{-10}$
and common positive factors $r,s$ such that on $F$,
\[
 |r_i-r|\le10^{-9}r,\qquad |s_i-s|\le10^{-9}s .
\]
On the same set $|H(\E_\nu A_{i\cdot}-m_i)/m_i|\le10^{-6}$ and the
blue analogue holds. In particular the scaled matrices
$x_{ij}=rR_{ij}$ and $y_{ij}=sP_{ij}$ are common to all four tests.
At pivot $i$ the actual arguments $t_j=R_{ij}r_j$ and
$t'_j=P_{ij}s_j$ therefore have relative errors at most $10^{-9}$
from $x_{ij},y_{ij}$, respectively.

\paragraph{Prices at a pivot.}
Put $E_H(t)=(1+t/H)_+^H$ and $B_H(t,t')=E_H(t)E_H(t')$.
Tilting the red column by $f=1+\alpha(A_{i\cdot}/m_i-1)$
replaces its weight by a multiple of $\nu f^{1/h}$. Before
normalisation the ratio of the new row base to the old one at $j$
is $1+\alpha t_j/H$. The normalisation costs a factor
$(\E_\nu f^{1/h})^{hH}$. The corresponding blue formula uses $t'_j$.
For the full tilt, the logarithmic cost is at most $-J\log p+\eta$.
For a partial tilt $\phi$ it is at most $JD_p(\phi)+2\eta$.
These are the bounds of \cite[Section 4.4]{tanaka}, implemented in
\src{PushTiltCosts}. For the partial tilt the limiting log cost at
powered mass $m_i$ is $JD_{m_i}(\phi)$ when the two masses coincide.
The discrepancy bound above costs at most $\eta$ in the limit,
and $D_{m_i}(\phi)\le D_p(\phi)$. Taking $H$ large absorbs the
remaining error. The partial tilts of Table~\ref{plans} lie strictly
between zero and one.

With full red tilt and partial blue tilt $\theta$, keep the red
neighbours of $i$ in $I,Y$ and decrease $k$ by one. The gain is
$e^{-u}$. Exchange the colours for the other move, now using $\phi$
on the red column, and multiply by $\lambda$. Minimality and
\eqref{price} give
\[
 \sum_{\substack{j\in F\\ij\ {\rm red}}}\mu_j B_H(t_j,\theta t'_j)
 +\lambda\sum_{\substack{j\in F\\ij\ {\rm blue}}}
       \mu_j B_H(t'_j,\phi t_j)\le L .
\]
Assigning $j=i$ to the second sum adds at most $10^{-5}$ by the
singleton allowance in \eqref{joint} and $L\le1$. With no restriction
of the row set, each of $(1,-0.19)$, $(-0.19,1)$ and $(-0.19,-0.19)$
gives a sum at most $10^5$. Indeed the weight for the negative tilt is nonnegative
since $1.19-0.19/0.16>0$, and its log cost is at most
$J\log 1.19+\eta$ or $K\log 1.19+\eta$. Combining this with the full
cost and $J,K\le5.63$ suffices.

\paragraph{Comparison and reflection.}
For a plan in Table~\ref{plans} put
\[
 P_T(x,y)=Q(x,y)-0.0036(x^2+y^2)-T(x^2-y^2).
\]
For a red edge use $(x,y,t,t')$ in red--blue order and
$(\zeta,\rho,T')=(\theta,1,T)$. For blue and the diagonal put
blue first in all four arguments and use $(\phi,\lambda,-T)$.
Section~\ref{compare} proves
\begin{align}
 C_0+P_{T'}(x,y)&\le \rho B_H(t,\zeta t')+10^{-11}\big\{
 B_H(t,-0.19t')\notag\\[-2pt]
 &\hspace{39mm}+B_H(-0.19t,t')+B_H(-0.19t,-0.19t')\big\}.\label{env}
\end{align}
Since $P_{-T}(y,x)=P_T(x,y)$, the left side is the same polynomial
in the original coordinates on the whole row. Summing over $j\in F$
gives a row mean of $P_T$ strictly below
$L-C_0+0.000015$. The errors are at most $10^{-5}$ from the
diagonal, $3\cdot10^{-6}$ from the unrestricted tests and $10^{-10}$
from the missing mass. Reflecting the whole configuration gives
the opposite sign at the same pivot. Reflection exchanges the
columns and orders, leaving the normalised weights and the maximised
functional unchanged. All requirements on $H$ are finite in number
and hold for all sufficiently large $H$.
The two values of $L-C_0+0.000015$ are $-0.000793$ and
$0.000395$. Lemma~\ref{fourtests} contradicts the existence of the
maximiser and proves \eqref{joint}.

Finally take $Y=Z$ equal to the original set, $\ell=m$, $n=k$,
and $I$ the indicated vertices. With uniform weights and fixed
$0<\delta<p'-p$, $0<\gamma<q'-q$, the left side of \eqref{joint}
is at least a fixed positive multiple of $N^{1+J+K}$.
Taking logs and cancelling the two factors $N^\eta$ gives
\[
 (1+\tau+\sigma)\log N
 \le (u+\sigma d)k+(z+\tau c)m+(\tau+\sigma)C+O(1),
\]
where the constant is independent of $C,k,m,N$. Now use
\eqref{projection} and take $C$ large enough for the desired saving.
\end{proof}

\section{Checking the polynomial comparisons}\label{compare}

We detail the check of \eqref{env} because adding the signed quadratic
changes the discriminant in Tanaka's comparison.
Let $s=x+y$, $d=x-y$ in this section and write
$K(s)=B(1+vs)^{16}+D$. Then
\[
 P_{T'}(x,y)=As+K(s)(s^2-d^2)/4-0.0036d^2-T'sd.
\]
Assume $H\ge10^{36}$ and $|t-x|\le10^{-9}|x|$,
$|t'-y|\le10^{-9}|y|$. We need both parameter triples
$(\theta,1,T)$ and $(\phi,\lambda,-T)$ for each row of Table~\ref{plans}.

\paragraph{The compact comparison.}
For $|x|,|y|\le1024$ the main term and the last unrestricted term
on the right of \eqref{env} together dominate
\begin{equation}\label{compact}
 0.99999\{\rho\exp(x+\zeta y)+10^{-11}\exp(-0.19s)\}.
\end{equation}
Indeed for $|a|\le1025$,
$H\log(1+a/H)\ge a-a^2/(H+a)$ by $\log b\ge1-1/b$.
The sum of the two changes of argument in either exponential costs
at most $2048\cdot10^{-9}$ in its logarithm, which leaves the stated
factor.

On an interval $s\in[l,b]$ choose a tangent point $\xi$ and rational
lower bounds $0\le c\le0.99999\rho e^\xi$ and
$0\le y_0\le0.99999\cdot10^{-11}e^{-0.19b}$.
Expression~\eqref{compact} is at least
$c(1-\xi+x+\zeta y)+y_0$. If the tangent is negative, positivity
of the exponential gives the same conclusion. Enclose $K(s)$ between
$K(l)$ and $\max(K(l),K(b))$ when $1+vl\ge0$, replacing the lower
bound by $D$ otherwise. For a candidate factor $\kappa$ put
\[
 e=c\left(1-\xi+\tfrac12(1+\zeta)s\right)+y_0-C_0-As-\kappa s^2/4.
\]
At each corner in $(s,\kappa)$ the tests are
\begin{equation}\label{disc}
 \kappa\ge0,\qquad e\ge0,\qquad
 [c(1-\zeta)+2T's]^2\le4(\kappa+0.0144)e .
\end{equation}
Indeed the difference to be proved nonnegative is
$e+[c(1-\zeta)+2T's]d/2+(\kappa+0.0144)d^2/4$.
For fixed $d$ this is affine in $\kappa$ and concave in $s$ at each
endpoint of the factor interval. Thus the four corners suffice for
every real $d$.

The lists in \src{Cloud} and \src{Rain} give successive right
endpoints and tangents in units of $10^{-5}$ from $-2048$ to $2048$.
Their respective cell counts in the two orientations are $(451,451)$
and $(3946,4468)$. The kernel checks all 9,316 cells by clearing
denominators in \eqref{disc}. For an exponential lower bound it starts
from $1+x/16^{11}$, rounded down on the lattice
$(10^{11}16^{11})^{-1}\mathbb Z$, and raises to the sixteenth power
eleven times, rounding down after each step. A negative starting value
can be replaced by zero. This follows from $1+t\le e^t$.

\paragraph{The tails.}
If $m=\max(|x|,|y|)\ge1024$, then $|1+vs|\le m$ and
$C_0+P_{T'}(x,y)\le8m^{18}$. When both arguments are nonnegative,
the principal product dominates $E_H(0.129m)$. In any other quadrant
one of the three unrestricted products dominates $E_H(0.18m)$
before multiplication by $10^{-11}$. This uses the relative error
bounds and $\zeta\ge0.13$. For $a=0.129$ and $0.18$ the function
$E_H(am)/m^{18}$ is increasing on this range, by logarithmic
differentiation. At $m=1024$ the preceding log estimate gives lower
bounds $10^2$ and $10^{13}$ respectively for the two ratios.
This proves \eqref{env} everywhere. The separate estimate on the
positive quadrant also allows the smaller tilts used to generate some
of the supporting lines.

\section{Closing the family}\label{closure}

The induction works on a finite list of coefficient pairs.
At a common constant $C$ assume all the lines hold in a given host.
For each line prove a positive saving in $C$ once $C$ is sufficiently
large. Take the minimum saving and maximum threshold over the list.
Starting with any valid host-dependent constant, for example the
threshold plus $\log(1+|V|)$ if the threshold is positive, subtract
the saving until the threshold is reached or crossed. Monotonicity
then gives a uniform constant \cite[Proposition 2.3]{tanaka}.
Thus lines in one extension may be used as supports for each other.
An earlier family retains its saving because its hypotheses follow
from the enlarged list.

\paragraph{Supporting estimates.}
The following is an inventory of the certificate. A line and its
reverse count once. The first four rows supply the last row with
its terminal estimates.
\begin{center}
\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Stage & Added & Total & Lean module\\
\midrule
Tanaka's family &66&66&\src{Astra/Starting}\\
One and two columns & $40+38$ &144&\src{Late}\\
Extended range of tilts &38&182&\src{Broad}\\
Asymmetric supports &14&196&\src{Connect}\\
Final diagonal estimate &1&197&\src{PushResult}\\
\bottomrule
\end{tabular}
\end{center}

We describe the checks needed to reproduce these inputs.
The first row reuses the 66 witnesses of \cite{lean}. For the next
40 one-column estimates we use \cite[Section 3]{tanaka}.
A local triple $(p,a,b)$ gives an arbitrary fixed saving on the
line $(a,b)$ when the ordered blue edge count is at most
$(1-p)N^2$. Two such estimates at the same $p$ may be interpolated
before taking a neighbourhood step. To see this, take their thresholds
for the same saving and use the larger one, then average their log
bounds with the prescribed weights. If the resulting coefficients
are at most $(A',B')$ and $e^{-B'}<1-p$, a smallest counterexample
in the sum of the orders to the improved global line $(A',B')$ has
every blue degree below $e^{-B'}N$. The local bound applies.
The same argument works if one input is a global line and the
local weight is positive, by increasing the requested local saving.

Here is more detail on the finite checks inside a local triple. In
the notation of the one-column induction let $w$ be the row weight,
$(a_0,c)$ a supported initial pair, and $(a_0,b_0)$ the initial stage
coefficients. At a stage with coefficients $(a',b')$, tilt $z'$ and
tangent parameter $y'$ the affine expression
\begin{align*}
 &z'(1-t)(-a'-\log p-w\log(1-y'))\\
 &\qquad +t(-b'+D_p(z')-w\log y')+w(1-z')(y'-t)
\end{align*}
must be negative at $t=Q_0,1$. Initially $Q_0=0$. A jump from
weight $w_0$ to $w>w_0$ uses an earlier local triple
$(r,a_1,b_1)$ in the same chain. It requires $0\le Q_0<1-r$
and increases in the two coefficients of at least
$(w-w_0)(a_1,b_1)$ coordinatewise. The last stage projects to a
pair dominating $(a',b'+c)/(1+w)$. The modules \texttt{Late0}
through \texttt{Late19} contain the ordered chains. The interpolation
step is in \src{OffKernel}.

The other 90 additions before the last line use the two-column
test of \cite[Sections 4--5]{tanaka} with new supports and grids.
The polynomial for that step has the form
$A_0 x+A_1 y+xy\{B_0(1+v_0s)^{16}+D_0\}$ with nonnegative
coefficients, with $A_0,A_1$ exchanged when the coordinates are
exchanged. No signed quadratic is needed there. The same tangent
test applies with the linear coefficient adjusted for $A_0-A_1$
and the quadratic coefficient $\kappa/4$. The last 52 of these
additions use the tail estimate of Section~\ref{compare} with
partial tilts down to $0.13$ and coefficient at least one on the
principal product. All these checks, including the implications
from local to global estimates, are part of the Lean proof.

\paragraph{The final sweep.}
Set $P=0.9999999$ and $\delta_0=10^{-8}$. The last list in
\src{PushResult} partitions the interval
\[
 [p_0,p_{18}]=[0.43249458594,\,0.56750531406]
\]
into 18 intervals. Within each interval $q=P-p$. The terminal
supports and $\tau,\sigma$ are fixed. All four prices are convex
in $p$. Indeed $D_p(\theta)$ is a sum of a perspective of
$x\log x$ at the affine pair $(p+(1-p)\theta,p)$ and a term
linear in $1-p$. The exponential is increasing and convex.
Both endpoints suffice, for a total of $18\cdot2\cdot4=144$ price
comparisons.

For example, on $[0.49973625717,0.49999995000]$ the witness uses
\[
 \begin{aligned}
 \tau&=2.65762094148,&\sigma&=2.65973002883,\\
 a&=1.06498578518,& b&=1.06452136151,\\
 c&=0.28125588728,& d&=0.28141293827 .
 \end{aligned}
\]
The two left sides of \eqref{projection}, divided by
$1+\tau+\sigma$, are at most $0.56650500888$. The two columns may
use different convex combinations of earlier supports. At this
interval the second uses a fraction $0.13412714295$ of one line
and the remainder of another. The \href{\repo/blob/v1/check.py}{rational check}
reads these weights, the lines and the endpoint data directly
from the proof files.

\begin{proof}[Proof of Theorem~\ref{main}]
Subdivide each interval into finitely many pieces of length at most
$\delta_0$. For a piece $[l,r]$ take $p=(l+r)/2$, $q=P-p$,
$p'=l+\delta_0$ and $q'=P-r+\delta_0$ in Proposition~\ref{project}.
Both margins are at least $\delta_0/2$.

A set of rows with red degree at least $(p_0+\delta_0)N$ and
blue degree at least $(P-p_{18}+\delta_0)N$ can be split at any
intermediate endpoint $a$. Every row has either red degree at least
$(a+\delta_0)N$ or blue degree at least $(P-a+\delta_0)N$ once
$(1-P-2\delta_0)N\ge1$, since the degrees sum to $N-1$.
Retain the larger part and repeat. The partition is finite, so a
fixed positive fraction survives. Bounded $N$ are covered by taking
$C$ large.

It remains to force these two minimum degrees. Both outside
comparisons
\[
 e^{-U}<1-p_0-\delta_0,\qquad
 e^{-U}<1-(P-p_{18})-\delta_0
\]
hold strictly. In a counterexample of minimum $k+m$ to the line
$(U,U)$ with saving one, each monochromatic degree is less than
$e^{-U}N$ by deleting the pivot and using the corresponding
neighbourhood. The two comparisons force the required lower
bounds for large $N$. Taking $M=1$ in Proposition~\ref{project}
now contradicts the choice of the counterexample.

This closes the family and gives \eqref{unequal}. If $b>\beta$, then
$\exp(2Uk+C)+1\le b^k$ for all sufficiently large $k$.
The strict comparison $2U<\log(3.1049885226)$ is certified in
\src{Endpoint}, proving the stated instance.
\end{proof}

\section{Verification and scope}

The \href{\repo/tree/v1}{archived source} contains all numerical
witnesses as Lean data. The search for coefficients uses floating
point optimisation. Verification begins with the rational witnesses
and makes no assumption about optimality of the search.
In particular the optimality assertion of Theorem~\ref{sharp} concerns
a universal row penalty. It gives no lower bound on the Ramsey
number or on the best base accessible by another choice of tests.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean module and declaration\\
\midrule
Row inequality & \src{PushMixed}, \texttt{sharp\_product}\\
Two-point necessity & \src{Optimal}, \texttt{least}\\
Contradiction at a common maximiser & \src{PushAverage}, \texttt{tests\_impossible}\\
Projection to degrees & \src{PushTwinProjection}, \texttt{joint\_band}\\
Closed family & \src{PushResult}, \texttt{closed}\\
Two unequal orders & \src{Endpoint}, \texttt{unequal}\\
Every base above $\beta$ & \src{Endpoint}, \texttt{endpointRamsey}\\
Explicit base for colourings & \src{Endpoint}, \texttt{precisionColours}\\
Least forcing order & \src{Growth}, \texttt{leastForcing}\\
Explicit Ramsey bound & \src{Endpoint}, \texttt{precisionRamsey}\\
Limit superior & \src{Growth}, \texttt{growth}\\
\bottomrule
\end{tabular}
\end{center}

In the formalisation, positivity of a kernel is used through its
action by entrywise multiplication on positive semidefinite matrices.
The requisite property is proved for Gram matrices. Theorem~\ref{sharp}
uses the usual equivalent Gram representation in its written proof.
The code proves the particular two-line majorisation used in the
certificate. The full tradeoff in Corollary~\ref{chord} follows by
the elementary calculation above.

The definition of a colouring in \src{Ramsey} is a Boolean function
on ordered pairs in $\{0,\ldots,n-1\}$. Only pairs with $i<j$ are
read. The conclusion requires a set of exactly the specified size.
This makes the statement directly checkable without interpreting the
internal graph or line definitions. The source uses Lean 4.35.0
with the Mathlib revision of \cite{lean}. The axiom reports for
the final theorems list only propositional extensionality, classical
choice and soundness of quotient types.

As a separate check, \href{\repo/blob/v1/check.py}{\texttt{check.py}}
recomputes the last four polynomial grids, the projections and the
endpoint comparisons. It uses the series for
$2\operatorname{arctanh}((x-1)/(x+1))$ with a geometric tail bound for
logarithms, and sixty downward-rounded squarings for exponentials.
The \href{\repo/blob/v1/stress.py}{two-line tests} include a
counterexample to replacing $0.165$ by $0.166$ in the row
correction underlying \eqref{lower}. These scripts are independent of the
Lean proof.

The vertex count in the colouring theorem avoids a possible
ambiguity in using a least element. The bound for unequal orders
guarantees that a forcing size exists even at the small orders to
which the eventual bound need not apply. Thus the set defining
$R(k,k)$ is nonempty for every $k$. In \src{Growth} we use this to
verify minimality and derive the bound on the limit superior directly
from the family of strict upper bases.

\raggedright

\begin{thebibliography}{9}
\small
\bibitem{cgms}
M.~Campos, S.~Griffiths, R.~Morris and J.~Sahasrabudhe.
\href{https://arxiv.org/abs/2303.09521}{An exponential improvement for diagonal Ramsey}.
\emph{Annals of Mathematics} \textbf{203} (2026), 869--932.
\bibitem{cfw}
G.~Chen, Q.~Fan and C.~Wang.
A new upper bound for diagonal Ramsey numbers $R(n,n)$.
\href{https://arxiv.org/abs/2612.04894v1}{arXiv:2612.04894v1} (2026).
\bibitem{tanaka}
T.~Tanaka. Two simultaneous neighbourhoods and a machine-checked upper
bound of $3.115^k$ for diagonal Ramsey numbers.
\href{https://hexagonmath.org/2612.02856v1}{hexagon:2612.02856v1} (2026).
\bibitem{lean}
T.~Tanaka. Lean 4 formalisation of the diagonal Ramsey bound.
\href{https://github.com/truth-mines/diagonal-ramsey-bound/tree/d4c86f1d9d70b650e6f0175f1dd542f06734247d}{\texttt{truth-mines/diagonal-ramsey-bound}, revision \texttt{d4c86f1}} (2026).
\bibitem{zbs}
Z.~Zhao, W.~Booth-Clibborn and C.~Schwahn.
A $(3.49\ldots)^k$ bound for diagonal Ramsey numbers.
\href{https://github.com/w2ll2am/diagonal-ramsey/tree/c2875f33a9d5c89f71c68f51b5767550570b5603}{Preprint and Lean formalisation, revision \texttt{c2875f3}} (2026).
\end{thebibliography}
\end{document}